\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,xcolor,microtype,fancyhdr}
\definecolor{ink}{HTML}{18374A}
\definecolor{accent}{HTML}{176C72}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdftitle={The average mixing rank of Kulli path windmills},
  pdfauthor={Daniel Cahill}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\schur}{\mathbin{\circ}}
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} The average mixing rank of\\[3pt]
Kulli path windmills\par}
\vspace{8pt}
{\large Daniel Cahill}\par
Independent researcher\par
\small ORCID: \href{https://orcid.org/0009-0009-0829-9389}{0009-0009-0829-9389}\par
\href{https://daniel-cahill.drakokorian.chatgpt.site/}{Research portfolio}
\par\medskip 3 January 2027
\end{center}
\begin{abstract}
Let \(G=K_1\vee(bP_m)\) be the graph formed by joining one hub to all
vertices of \(b\) disjoint copies of a path on \(m\) vertices. We prove
Kimmerling's Conjecture~5.1.5 for every \(m\geq1\) and \(b\geq2\):
the rank of the adjacency continuous-time quantum walk's average mixing
matrix is \(b\lceil m/2\rceil+1\) if \(b\geq3\), \(m+1\) for two
blades with even \(m\), and \(m+1-\lfloor m/4\rfloor\) for two blades with odd \(m\). The proof excludes collisions between inherited path eigenvalues
and the additional hub-coupled eigenvalues, then computes the span of
coordinatewise products within eigenspaces. A polynomial Vandermonde
argument accounts for all independent path-square vectors. The
accompanying Lean~4 project verifies the literal continuous-time
average limit and the full rank formula; two separate clean
kernel-checking runs agree on all authored audit declarations.
\end{abstract}

\section{The conjecture and the exact dynamical model}
In Chapter~5, \S5.1.3, pp.~63--64 of her 2023 dissertation,
Kimmerling~\cite{kim} conjectured the average mixing rank of Kulli path
windmills. This is the all-vertex hub construction, not the
endpoint-only gluing of paths treated in Chapter~4. The star case
\(m=1\) and the Dutch case \(m=2\) are already addressed in that work;
its inherited spectral construction and experimental evidence motivate
the unrestricted formula. Generic spectral mixing and coronal methods
also precede this work~\cite{godsil,cggz,corona}.

Write \(B=A(P_m)\), \(e=(1,\ldots,1)^{\mathsf T}\), and order the
vertices of \(G\) by a hub followed by the \(b\) blades. Its real
symmetric adjacency matrix is
\[
 A=\begin{pmatrix}0 & e^{\mathsf T}&\cdots&e^{\mathsf T}\\
 e&B&&0\\ \vdots&&\ddots&\\e&0&&B\end{pmatrix}.
\]
For real \(t\), let \(U(t)=\exp(itA)\) and define
\[
 M_T(i,j)=\frac1T\int_0^T |U(t)_{ij}|^2\,dt,\qquad
 \widehat M(i,j)=\lim_{T\to\infty}M_T(i,j).
\]
We use the usual adjacency walk and ordinary uniform continuous-time
average. No time subsampling, altered Hamiltonian, or assumption of
simple spectrum is made.

\begin{theorem}[Kimmerling, Conjecture 5.1.5]\label{th:main}
For every pair of integers \(m\geq1\) and \(b\geq2\), the displayed
limit exists at all vertex pairs, and its real matrix rank satisfies
\[
 \rank\widehat M=
 \begin{cases}
 b\lceil m/2\rceil+1,&b\geq3,\\
 m+1,&b=2,\ m\text{ even},\\
 m+1-\lfloor m/4\rfloor,&b=2,\ m\text{ odd}.
 \end{cases}
\]
\end{theorem}

\section{Path recurrences and the spectral separation}
Let \(N=m+1\), let \(R\) reverse the path coordinates, and write
\(p=\lceil m/2\rceil\), \(s=\lfloor m/2\rfloor\).
An eigenvector of \(B\) for eigenvalue \(\theta\) satisfies
\begin{equation}\label{eq:path}
 x_0=x_N=0,\qquad \theta x_i=x_{i-1}+x_{i+1}\quad(1\leq i\leq m).
\end{equation}
The entire vector is determined by \(x_1\); when nonzero we normalize
\(x_1=1\). Consequently each path eigenspace is one-dimensional and
the real symmetric matrix \(B\) has \(m\) distinct eigenvalues.
Reversal commutes with \(B\), so \(Rx=\sigma x\) with
\(\sigma\in\{1,-1\}\). The last entry is \(x_m=\sigma\).
Both \(2-\theta\) and \(2+\theta\) are strictly positive. In fact,
using \eqref{eq:path},
\[
 \sum_{i=0}^{m}(x_{i+1}\pm x_i)^2
    =(2\pm\theta)\sum_{i=1}^{m}x_i^2>0,
\]
the first summand being one. We therefore have \(-2<\theta<2\).
Summing \eqref{eq:path} gives
\[
 (\theta-2)\sum_{i=1}^m x_i=-x_1-x_m.
\]
Thus a reflection-even eigenvector has nonzero sum
\(-2/(\theta-2)\), while a reflection-odd eigenvector has sum zero.

A full windmill eigenvector of eigenvalue \(\lambda\), with hub
coordinate \(\beta\) and blade vectors \(u_a\), satisfies
\begin{equation}\label{eq:full}
 (\lambda I-B)u_a=\beta e\quad(1\leq a\leq b),\qquad
 \lambda\beta=\sum_{a=1}^b e^{\mathsf T}u_a.
\end{equation}
If \(\lambda=\theta\) is a path eigenvalue with reflection-even
normalized eigenvector \(x\), multiplying a blade equation by
\(x^{\mathsf T}\) shows that \(\beta=0\), since \(e^{\mathsf T}x\neq0\).
For reflection-odd path eigenvalues, this orthogonality alone
does not rule out a hub-coupled collision. The next lemma does so.

\begin{lemma}[No inherited/native collision]\label{lem:collision}
Every eigenvector of \(A\) whose eigenvalue belongs to the path
spectrum has zero hub coordinate.
\end{lemma}
\begin{proof}
It remains to consider reflection-odd \(x\), so that \(x_1=1\),
\(x_m=-1\) and \(\sum_i x_i=0\). Form the auxiliary sequence
\[
 c_0=c_N=1,\qquad c_i=\frac{\theta}{2}x_i-x_{i-1}
                     \quad(1\leq i\leq m).
\]
By \eqref{eq:path}, \(c_{i-1}+c_{i+1}=\theta c_i\) at every interior
index. At the endpoints use \(x_0=x_N=0,\ x_1=1,\ x_m=-1\)
in the same recurrence. Moreover,
\[
 \sum_{i=1}^m c_i
   =\frac{\theta}{2}\sum_i x_i-\sum_{i=1}^m x_{i-1}=-1.
\]
It follows that the vector \(w_i=(1-c_i)/(\theta-2)\),
extended by \(w_0=w_N=0\), satisfies
\[
 (\theta I-B)w=e,\qquad e^{\mathsf T}w=\frac{N}{\theta-2}.
\]
Every solution of \((\theta I-B)u=\beta e\) differs from
\(\beta w\) by a multiple of \(x\); hence
\(e^{\mathsf T}u=\beta N/(\theta-2)\).
If \(\beta\neq0\), the hub equation of \eqref{eq:full} yields
\[
                   \theta(\theta-2)=bN.
\]
This is impossible for \(m\geq3\), because \(-2<\theta<2\)
implies \(\theta(\theta-2)<8\), whereas \(bN\geq8\).
For \(m=2\) the sole reflection-odd path eigenvalue is \(-1\),
so the left side equals \(3\) and the right side is at least \(6\).
For \(m=1\) there is no nonzero reflection-odd path vector.
These cases exhaust the possibilities.
\end{proof}

\paragraph{Inherited eigenspaces.}
For each path eigenpair, Lemma~\ref{lem:collision} and
\eqref{eq:full} give the full eigenspace of \(A\) at \(\theta\):
\[
 \left\{(0,a_1x,\ldots,a_bx):
 \begin{array}{ll}
 (a_1,\ldots,a_b)\in\R^b, & Rx=-x,\\
 \sum_a a_a=0, & Rx=x.
 \end{array}\right\}.
\]
These spaces have positive dimension for \(b\geq2\). In the
orthonormal path basis, the blade projectors are respectively
\(I_b\) and \(H_b=I_b-J_b/b\), where \(J_b\) is all ones.
This agrees with the inherited spectral structure in the thesis.

\paragraph{Native eigenspaces.}
For an eigenvalue outside the path spectrum, \(\lambda I-B\) is
invertible, and \eqref{eq:full} forces all blades to be equal.
Their profile is reflection-even because the forcing \(\beta e\)
is, and the solution is unique. Any nonzero eigenvector has
\(\beta\neq0\). Such an eigenspace is one-dimensional, as the hub
determines the entire vector. At least one such eigenvalue exists:
otherwise every eigenvector in a real orthonormal eigenbasis of \(A\)
would have zero hub coordinate, contradicting completeness.
In fact the complementary invariant space has dimension \(p+1\).
The coronal approach to this type of hub coupling is classical:
McLeman and McNicholas~\cite{corona} give a general corona
characteristic polynomial and a path coronal (Theorem~2 and
Proposition~11). The role of the collision argument here is to
justify the exact distinct-eigenspace rank calculation.

\section{The average mixing matrix and the product span}
For any real symmetric matrix \(A\), take a real orthonormal
eigenbasis \(v_j\), with eigenvalues \(\lambda_j\) repeated according
to multiplicity. For vertices \(i,k\),
\[
 U(t)_{ik}=\sum_j e^{it\lambda_j}v_j(i)v_j(k).
\]
The squared modulus expands into a finite sum of pair frequencies.
Since the coefficients are real and pairing the two orders cancels
the imaginary parts, the relevant average of each frequency is
\[
 \frac1T\int_0^T\cos((\lambda_j-\lambda_l)t)\,dt
 =\begin{cases}
 1,&\lambda_j=\lambda_l,\\
 \dfrac{\sin((\lambda_j-\lambda_l)T)}
 {T(\lambda_j-\lambda_l)},&\lambda_j\neq\lambda_l.
 \end{cases}
\]
For unequal eigenvalues this tends to zero as \(T\to\infty\).
The finite sum proves existence of the stated entrywise limit, with
\begin{equation}\label{eq:gram}
 \widehat M=\sum_{\lambda_j=\lambda_l}
  (v_j\schur v_l)(v_j\schur v_l)^{\mathsf T}=GG^{\mathsf T},
\end{equation}
where \(G\) has one column \(v_j\schur v_l\) for every ordered
equal-eigenvalue pair, and \(\schur\) means coordinatewise product.
Equivalently this is the usual sum of Schur squares of the distinct
spectral projectors. These spectral mixing identities and their
commutant interpretation are established in
Godsil~\cite{godsil} and Coutinho--Godsil--Guo--Zhan~\cite{cggz}.

Because \(\ker(GG^{\mathsf T})=\ker(G^{\mathsf T})\),
equation~\eqref{eq:gram} implies
\begin{equation}\label{eq:rankspan}
 \rank\widehat M=\dim \mathcal S,\qquad
 \mathcal S=\spn\{u\schur v:\ Au=\lambda u,\ Av=\lambda v\}.
\end{equation}
The equality of the column span with the space on the right follows
from bilinearity and expansion of each eigenspace in the chosen
orthonormal basis. In particular, products within repeated inherited
eigenspaces, not only squares of an arbitrarily selected eigenbasis,
must be included.

\section{How many independent path-square vectors?}
Let \(E\subseteq\R^m\) be the reflection-even subspace, of dimension
\(p\). For a normalized path vector \(x\), write \(q(x)=x\schur x\).
We have \(q(x)\in E\). Replacing \(x_i\) by
\((-1)^{i-1}x_i\) changes eigenvalue \(\theta\) to \(-\theta\) but
leaves \(q(x)\) unchanged. This pairs the simple path eigenvalues,
with at most one fixed eigenvalue zero.

\begin{lemma}[Path-square independence]\label{lem:ind}
If \(x^{(1)},\ldots,x^{(d)}\) are normalized path eigenvectors
whose squared eigenvalues are pairwise distinct, their square
vectors are linearly independent. In particular all path-square
vectors span \(E\).
\end{lemma}
\begin{proof}
Define monic polynomials \(E_k(X),O_k(X)\) recursively:
\[
 E_0=O_0=1,\qquad E_{k+1}=XO_k-E_k,\qquad
 O_{k+1}=E_{k+1}-O_k.
\]
Both have degree \(k\) at index \(k\), by induction on the recurrence.
The path recurrence and \(x_1=1\) then give
\[
 x_{2k+1}=E_k(\theta^2),\qquad
 x_{2k+2}=\theta O_k(\theta^2)
\]
whenever the coordinate belongs to the path. It follows that
\(x_i^2=P_{i-1}(\theta^2)\) with \(P_j\) monic of degree \(j\):
use \(P_{2k}=E_k^2\) and \(P_{2k+1}=XO_k^2\).
For \(d\) distinct squared eigenvalues, evaluation of
\(P_0,\dots,P_{d-1}\) is an invertible matrix: changing from monomials
to these polynomials is unit triangular, and the monomial evaluation
matrix is Vandermonde. The first \(d\) coordinates of the square
vectors therefore already show independence. There are exactly \(p\)
distinct squared eigenvalues, by simplicity, sign pairing, and the
possible single zero. Taking a representative of each pair gives
\(p\) independent vectors in \(E\), hence spans it.
\end{proof}
The conclusion about the full square span also follows from the
known adjacency path average-mixing formula
\((2J+I+R)/(2(m+1))\) in Godsil~\cite[Lemma~4.3]{godsil}.
The polynomial argument above is self-contained and is the route
used by the accompanying formal proof.

Let \(D\) denote the span of squares of reflection-odd path
eigenvectors. The trace of reversal equals \(m\bmod2\) as a
permutation matrix, and its eigenbasis signs are \(1\) or \(-1\).
Hence the number of reflection-odd path eigenvalues is \(s\).
Alternation changes the reflection sign by \((-1)^{m-1}\).
If \(m\) is even, sign pairing exchanges the two reflection signs
and each complementary eigenvalue pair contains exactly one odd
vector; thus \(\dim D=s=p\).
If \(m\) is odd, sign pairing preserves the reflection sign and
there is at most one fixed point, so the \(s\) odd eigenvalues give
\(\lceil s/2\rceil\) distinct squares. By Lemma~\ref{lem:ind},
\begin{equation}\label{eq:dimD}
 \dim D=\begin{cases}
 m/2,&m\text{ even},\\
 \lceil\lfloor m/2\rfloor/2\rceil,&m\text{ odd}.
 \end{cases}
\end{equation}
This includes \(m=1\), when \(D=\{0\}\).

\section{The rank calculation}
For inherited vectors of the same eigenvalue \(\theta\), the
coordinatewise product has zero hub and blade profile
\(a_c d_c\,q(x)\) in blade \(c\). If the path vector is
reflection-odd, the coefficient vectors \(a,d\) are unconstrained.
If it is reflection-even, both must have zero sum. Every native
eigenvector is uniform across blades with reflection-even profile,
and gives a product with nonzero hub coordinate when squared.

\subsection{At least three blades}
Let \(b\geq3\), and fix a target blade \(c\). Write \(e_a\)
for the standard basis vector of the blade coefficient space. In the
reflection-odd inherited case, use coefficient vectors concentrated
on that blade. In the reflection-even case choose distinct
\(d,f\neq c\); the two zero-sum coefficient vectors
\(e_c-e_d\) and \(e_c-e_f\) have coordinatewise product \(e_c\).
Thus an arbitrary single-blade copy of every path square belongs to
\(\mathcal S\).
By Lemma~\ref{lem:ind} the entire zero-hub space with independently
chosen reflection-even blade profiles is present. It has dimension
\(bp\). A nonzero native square gives a new direction at the hub.
All products already lie in the space of arbitrary hub value and
reflection-even vectors on every blade, of dimension \(bp+1\).
Therefore \(\dim\mathcal S=bp+1\).

In spectral projector notation the same distinction is
\[
 H_b\schur H_b=(1-2/b)I_b+J_b/b^2.
\]
It is invertible when \(b\geq3\), which explains why zero-sum
inherited eigenspaces still generate all the individual blade
directions in the product span.

\subsection{Exactly two blades}
For \(b=2\), write an ordered blade pair as
\((u+v,u-v)\), i.e. uniform and difference components.
The zero-sum coefficient vectors for reflection-even path modes
are multiples of \((1,-1)\). Their coordinatewise products are
uniform; reflection-odd modes allow arbitrary coefficients and
supply both uniform and difference directions. All path squares
span \(E\), so the entire uniform zero-hub sector has dimension \(p\).
Precisely the odd path-square span \(D\) is available in the
difference sector, with dimension \eqref{eq:dimD}.
Native products are uniform and reflection-even. A nonzero native
square supplies one additional hub direction; no native product
can introduce any new difference direction. Therefore
\[
                   \dim\mathcal S=1+p+\dim D.
\]
For \(m=2k\) this is \(1+2k=m+1\); for \(m=2k+1\) it is
\[
 1+(k+1)+\lceil k/2\rceil=m+1-\lfloor m/4\rfloor.
\]
Together with \eqref{eq:rankspan}, this proves all cases
of Theorem~\ref{th:main}. The range \(b=1\) is outside the
original conjecture, and no assertion about that case is needed.

\section{Formal verification and reproduction}
The accompanying source archive includes the complete
Lean~4 formalization, exact dependency pins, build order, a
reproduction script, and the original outputs of both clean
kernel-checking runs. The archive maps any zero-byte successful logs
to their exact empty-file digest, so they can be reconstructed without
loss. The main declaration is
\texttt{Windmill.original\_C515} in \texttt{Windmill/Dynamics.lean}.
It states, for all natural \(m,b\) with \(0<m\), \(2\le b\), existence
of a real matrix \(M\) such that at every vertex pair the literal
\texttt{finiteTimeAverage (adjacency m b)} converges along
\texttt{Filter.atTop} to \(M_{ik}\), and
\[
 M.\mathrm{rank}=
 \begin{cases}
  \text{if }m\bmod2=0\text{ then }m+1
      \text{ else }m+1-m/4,&b=2,\\
  b((m+1)/2)+1,&b\neq2.
 \end{cases}
\]
Integer divisions here are Lean's natural-number divisions.
The vertex type is \texttt{Option (Fin b} \(\times\) \texttt{Fin m)}:
\texttt{none} is the hub; \texttt{some (a,i)} is the actual blade
vertex with zero-based path index. The adjacency is literal, the
walk is the complexified matrix exponential, and the finite-time
average is the interval integral of its entry's squared norm
divided by \(T\). No external numerical oracle or
unproved model-equivalence assumption is used.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.30\linewidth}>{\raggedright\arraybackslash}p{0.64\linewidth}@{}}
\toprule
Source component & Mathematical correspondence\\
\midrule
\texttt{Graph}, \texttt{Recurrence}, \texttt{PathSymmetry}
  & Vertices, adjacency, boundary recurrence, endpoint sign and strict spectral bounds.\\
\texttt{Collision}, \texttt{GraphActions}, \texttt{Eigenspaces}
  & Particular solution, noncollision, full inherited/native classification.\\
\texttt{MixingGram}
  & Real spectral basis, equal-eigenvalue product space, Gram-rank equality.\\
\texttt{PathSquares}, \texttt{PathSpectrum}, \texttt{SpectralCounts}
  & Monic-polynomial evaluation, sign involution and trace/cardinality counts.\\
\texttt{RankSpaces}, \texttt{RankFinal}
  & Exact range dimensions, both blade-count branches.\\
\texttt{Dynamics}
  & Complex matrix exponential, squared-modulus expansion, integral limit, original theorem.\\
\texttt{EndpointAudit}, \texttt{AllAudit}
  & Printed endpoint type and five key axiom checks; all authored declaration checks.\\
\bottomrule
\end{tabular}
\end{center}
The formal proof uses Mathlib's~\cite{mathlib} real symmetric spectral theorem,
polynomial and Vandermonde theory, finite-dimensional linear
algebra, complex matrix exponential and real integration/limit
theory. It proves the dynamical correspondence rather than
assuming the Schur-square formula.

\paragraph{Actual build evidence.}
The project was checked using Lean \texttt{v4.19.0}, Mathlib commit
\texttt{c44e0c8ee63ca166450922a373c7409c5d26b00b}, and the
eight exact subordinate dependency revisions recorded in the
included upstream lock. The 13 substantive modules, aggregate
module, and two audit modules all passed in two separate blank
project directories (16~of~16 modules). Both runs used trust level
zero, one Lean thread and warnings as errors, and produced identical
per-module compiler output bytes. The 20 source-and-pin inventory
entries also match both builds exactly.

There are 191 distinct named authored declarations in the full
audit: 189 use the standard Lean foundations
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound};
one uses \texttt{propext} and \texttt{Quot.sound}; and one is
axiom-free. The five central endpoint audit rows use only the
standard trio. There are no additional user axioms, admitted
proofs, or unchecked computation in the result.
The archive preserves the exact replayed source bytes, including
two historical module-local status comments; those comments do not
describe the completed project as a whole. The final
\texttt{Dynamics} theorem and the actual audit outputs establish
the verified status. See \texttt{README.md} for instructions,
the exact manifest and the scope of the supplied replay evidence.

\section*{Credit, scope and disclosure}
Kimmerling's original conjecture, prior small cases and spectral
decomposition are expressly credited. The earlier path formula,
generic average-mixing framework and coronal methods are not
claimed as new. The contribution asserted here is the complete
rank proof for the precise all-vertex Kulli path windmills of
Conjecture~5.1.5; we make no claim of exhaustive priority over
unindexed literature.

Daniel Cahill directed the research. Mathematical derivation,
formalization and manuscript preparation used AI assistance.
Independent mathematical and source-correspondence checks and a
separate clean Lean kernel replay were also AI-assisted. These
checks do not constitute human editorial peer review, and no
claim is made that the author personally reproduced each proof
step. The manuscript is offered under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0};
third-party dependencies retain their respective licenses.

\end{document}